\documentclass[11pt]{article}

\usepackage[margin=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Sn}{S_n}
\newcommand{\dist}{d_{\mathrm H}}
\newcommand{\Dopt}{D_n^*}
\newcommand{\N}{N}

\hypersetup{
  pdftitle={Exact High-Rate Distortion for Random-Access Coding of Permutations},
  pdfauthor={Ian D'Ambrosio}
}

\title{Exact High-Rate Distortion for\\
Random-Access Coding of Permutations}
\author{Ian D'Ambrosio\\
\small Nth Research Collective}
\date{15 August 2026}

\begin{document}
\maketitle

\begin{abstract}
A sender observes a uniformly random permutation $\pi\in S_n$, sends one of
$M$ messages before learning which coordinate will be queried, and a receiver
must later predict $\pi(q)$ for a uniformly random query $q$.  We determine the
finite optimum under average query error throughout the high-rate range.  For
$n!/n\le M\le n!$,
\[
  D_n^*(M)=\frac{2(n!-M)}{n\,n!}.
\]
The converse follows from a local statement: for any $c$ distinct permutations
and any reconstruction word in $[n]^n$, their total Hamming distance to that
word is at least $2(c-1)$.  Achievability partitions $S_n$ into transposition
stars and then splits arbitrary leaves into singleton messages.  Each extra
message in this range removes exactly two unnormalized source-coordinate
errors.  Finite private or shared randomization cannot improve the optimum,
and the associated integer-message inverse is explicit.  Lean 4 checks the
deterministic theorem for every $n$ and every integer $M$ in the stated range,
including arbitrary reconstruction words, together with a rational
finite-mixture converse.  A
separate frozen-format application bounds 96-item abstract distortion between
approximately $0.369102\%$ and $2.003370\%$.  That application concerns one
specified packet format, not arbitrary 256-byte protocols or learned transfer.
\end{abstract}


\section{Introduction}

A permutation can be viewed as a table of $n$ keys paired bijectively with $n$
labels.  A sender knows the complete table but must communicate before learning
which key will later be queried.  The source coordinates are strongly
dependent: learning $n-1$ values determines the last, and two different
permutations can never disagree in exactly one coordinate.  These constraints
make the problem different from ordinary one-way \textsc{Index} on an
unconstrained string.

We study the one-shot problem exactly.  The source is uniform on $S_n$, the
query is uniform on $[n]$, and the loss is the indicator of an incorrect
coordinate answer.  The encoder has at most $M$ messages.  The decoder is not
required to reconstruct a permutation; each message may specify an arbitrary
word in $[n]^n$.  This reconstruction class is important.  A nonbijective word
can lie at Hamming distance one from two permutations even though the
radius-one ball around a permutation contains no other permutation.

Our main result gives an affine finite-block curve for every integer message
count in the high-rate interval $[(n-1)!,n!]$.  The proof has two matching
parts.  A cell lemma bounds the total loss inside every encoder fiber, including fibers
decoded by nonpermutations.  A star decomposition of $S_n$ attains that bound
at the left endpoint, and splitting leaves into singleton cells attains every
intermediate message count.

Prior permutation source-coding results use other distortion metrics, while
Hamming-metric permutation codes principally optimize packing or worst-case
covering.  Section~\ref{sec:related} gives the precise comparison.

\paragraph{Contributions.}
We prove the operational optimum, the integer-message inverse, and the absence
of any gain from randomization.  The proof isolates an unrestricted-center cell
bound and a matching star construction.  The theorem is formalized in Lean,
and Section~\ref{sec:packet} gives a secondary application to one fixed packet
language.  No empirical system claim enters the theorem.

\section{Problem and exact result}\label{sec:model}

For every positive integer $k$, write $[k]=\{1,\ldots,k\}$.  Let $\Sn$ be the
permutations of $[n]$.
For functions $x,y:[n]\to[n]$, let
\[
  \dist(x,y)=\bigl|\{i\in[n]:x(i)\ne y(i)\}\bigr|
\]
be their Hamming distance.  A deterministic code with at most $M$ messages is
a pair
\[
  e:\Sn\to[M],\qquad
  d:[M]\times[n]\to[n].
\]
The encoder sees the complete permutation but not the later query.  Its
average query distortion is
\begin{equation}\label{eq:distortion}
  D(e,d)=\frac{1}{n\,n!}
  \sum_{\pi\in\Sn}\sum_{q=1}^n
  \mathbf 1\{d(e(\pi),q)\ne\pi(q)\}.
\end{equation}
Equivalently, if $d_m(q)=d(m,q)$, then the numerator is
$\sum_{\pi\in\Sn}\dist(\pi,d_{e(\pi)})$.  Define
\[
  \Dopt(M)=\min_{e,d}D(e,d).
\]
Unused message names are allowed.  The construction below uses exactly $M$
nonempty cells.

\begin{theorem}[Exact high-rate curve]\label{thm:main}
Let $n$ and $M$ be positive integers, set $\N=n!$, and suppose
$\N/n\le M\le\N$.  Then
\begin{equation}\label{eq:main}
  \Dopt(M)=\frac{2(\N-M)}{n\N}.
\end{equation}
The same optimum holds when the encoder and decoder use finite private or
shared randomness and performance is measured in expectation.
\end{theorem}

\par\medskip
\noindent\begin{minipage}{\linewidth}
\hrule height .8pt\smallskip
\textbf{Algorithm 1. Encoding and answering one query by splitting stars}\par\smallskip
\small
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\toprule
Parameter & Value or range & Role\\
\midrule
$n,N$ & $n\ge1$, $N=n!$ & Table size and number of permutations\\
$M,s$ & $N/n\le M\le N$, $s=M-N/n$ & Messages and leaves to split\\
$\pi,q$ & $\pi\in S_n$, $q\in[n]$ & Input and later query\\
$\beta$ & $\beta\in S_n$, $\beta(1)=1$ & Root of a star\\
\bottomrule
\end{tabular*}\par\smallskip
\noindent 1.\enspace List the roots $\beta$ in lexicographic order. Give each root one message.\hfill{\footnotesize\S\ref{sec:stars}}\par
\noindent 2.\enspace List the leaves $\pi$ with $\pi(1)\ne1$ in lexicographic order.\hfill{\footnotesize\S\ref{sec:stars}}\par
\noindent 3.\enspace Give the first $s$ leaves their own messages in that order.\hfill{\footnotesize\S\ref{sec:splits}}\par
\noindent 4.\enspace If $\pi$ has its own message, send it. This includes every root.\hfill{\footnotesize\S\ref{sec:splits}}\par
\noindent 5.\enspace Otherwise send the message of $\beta=(1\ \pi(1))\circ\pi$, swapping values.\hfill{\footnotesize\S\ref{sec:stars}}\par
\noindent 6.\enspace At query time, return entry $q$ of the permutation named by the message.\hfill{\footnotesize\S\ref{sec:splits}}\par
\smallskip\hrule height .8pt
\end{minipage}\par\smallskip
For $n=3$ and $M=3$, the roots are $123$ and $132$. Split the leaf $213$.
The input $231$ still uses root $132$. At $q=2$ both give $3$, while the
answers at $q=1,3$ differ. The singleton $213$ answers every query correctly.

For a target distortion $D$ in the segment covered by the theorem, define the
minimum message count and rate by
\[
  M_n(D)=\min\{M:\Dopt(M)\le D\},
  \qquad R_n(D)=\log_2 M_n(D).
\]
Here $R_n(D)$ is the message-alphabet log-cardinality in bits, not a rate
normalized by $n$.

\begin{corollary}[Integer-message rate inverse]\label{cor:inverse}
For every real $D$ with $0\le D\le2(n-1)/n^2$,
\begin{equation}\label{eq:inverse}
  M_n(D)=\left\lceil n!\left(1-\frac{nD}{2}\right)\right\rceil,
  \qquad
  R_n(D)=\log_2\left\lceil n!\left(1-\frac{nD}{2}\right)\right\rceil.
\end{equation}
\end{corollary}

The upper distortion endpoint corresponds to $M=n!/n=(n-1)!$; the zero
endpoint corresponds to $M=n!$.  We make no claim that \eqref{eq:main}
extends below this message range.  It already fails at $n=3,M=1$.

\section{The unrestricted-center cell bound}\label{sec:cell}

The converse rests on the geometry of a Hamming ball whose center need not be
a permutation.

\begin{lemma}\label{lem:two}
Two distinct permutations have Hamming distance at least two.
\end{lemma}

\begin{proof}
If two permutations differed only at coordinate $i$, then the second
permutation would have to place the missing value at another coordinate.  That
coordinate would also differ, a contradiction.
\end{proof}

\begin{lemma}[Two one-coordinate repairs]\label{lem:repairs}
For every function $f:[n]\to[n]$, at most two permutations lie within Hamming
distance one of $f$.
\end{lemma}

\begin{proof}
If $f$ is bijective, it is itself a permutation, so Lemma~\ref{lem:two} leaves
only $f$ in the radius-one ball.  Suppose $f$ is not bijective.  Any
permutation $\pi$ at distance one from $f$ differs at a unique coordinate
$i$.  Relative to $\pi$, changing coordinate $i$ to obtain $f$ removes the
value $\pi(i)$ and duplicates the value $f(i)$.  If $j$ is the unique position
with $\pi(j)=f(i)$, then $j\ne i$, and $f(i)=f(j)$ is the only duplicated
value.  The value $\pi(i)$ is the only missing value.  A one-coordinate repair
must replace either position $i$ or position $j$ by that missing value, so
there are at most two choices.
\end{proof}

\begin{lemma}[Cell bound]\label{lem:cell}
Let $C\subseteq\Sn$ be a nonempty set of $c$ distinct permutations, and let
$f:[n]\to[n]$ be arbitrary.  Then
\begin{equation}\label{eq:cell}
  \sum_{\pi\in C}\dist(\pi,f)\ge2(c-1).
\end{equation}
\end{lemma}

\begin{proof}
If $f$ is a permutation, at most one member of $C$ has distance zero, and every
other member has distance at least two by Lemma~\ref{lem:two}.  This gives
\eqref{eq:cell}.

If $f$ is not a permutation, every member has distance at least one.  By
Lemma~\ref{lem:repairs}, at most two members have distance one; all others have
distance at least two.  The claim is trivial for $c=1$.  For $c\ge2$, if $r$
members have distance one, where $0\le r\le2$, then
\[
  \sum_{\pi\in C}\dist(\pi,f)
  \ge r+2(c-r)=2c-r\ge2(c-1).
\]
\end{proof}

The possibility $r=2$ is real.  For $n=2$, the nonbijective center $(1,1)$ is
at distance one from both permutations.  This is why a theorem about Hamming
balls centered only at permutations would not prove Lemma~\ref{lem:cell}.

\section{Converse and matching star codes}\label{sec:proof}

\subsection{Converse}

Fix a code $(e,d)$.  Its nonempty encoder fibers form a partition
$C_1,\ldots,C_u$ of $\Sn$, where $u\le M$.  Applying
Lemma~\ref{lem:cell} to each fiber and its decoder center gives
\begin{align*}
  n\N D(e,d)
  &=\sum_{j=1}^u\sum_{\pi\in C_j}\dist(\pi,d_j)\\
  &\ge2\sum_{j=1}^u(|C_j|-1)
   =2(\N-u)
   \ge2(\N-M).
\end{align*}
Dividing by $n\N$ proves the lower bound in \eqref{eq:main}.  Notice that the
argument already permits every function-valued coordinate decoder and every
pattern of unused messages.

\subsection{The star partition}\label{sec:stars}

Let
\[
  B=\{\beta\in\Sn:\beta(1)=1\}.
\]
For $\beta\in B$, define its star
\begin{equation}\label{eq:star}
  C_\beta=\{\beta\}\cup
  \{(1\ j)\circ\beta:2\le j\le n\},
\end{equation}
where the transposition acts on output values.  Every $\pi\in\Sn$ belongs to
exactly one such star.  If $\pi(1)=1$, then $\pi$ is the root.  Otherwise, set
$j=\pi(1)$ and $\beta=(1\ j)\circ\pi$; then $\beta(1)=1$ and
$\pi=(1\ j)\circ\beta$.  Therefore the $|B|=(n-1)!=\N/n$ stars partition
$\Sn$.

Use one message for each star and decode it as its root $\beta$.  Every
nonroot leaf differs from $\beta$ at exactly the two preimages of the swapped
values, so each star has total loss $2(n-1)$.  The whole code has
\[
  \frac{\N}{n}\,2(n-1)=2\left(\N-\frac{\N}{n}\right)
\]
errors, which attains the converse at $M=\N/n$.

\subsection{Every intermediate message count}\label{sec:splits}

Starting from the star partition, choose any nonroot leaf and give it a new
singleton message decoded as itself.  The residual star is still decoded as
its root.  This operation increases the number of messages by one and reduces
total loss by exactly two.  Each star has $n-1$ leaves, so across all stars we
may perform any number
\[
  0\le s\le\frac{\N}{n}(n-1)=\N-\frac{\N}{n}
\]
of splits.  Taking $s=M-\N/n$ yields exactly $M$ nonempty cells and total loss
\[
  2\left(\N-\frac{\N}{n}\right)-2s=2(\N-M).
\]
This proves achievability and completes the deterministic part of
Theorem~\ref{thm:main}.

\section{Randomization and the rate inverse}\label{sec:random}

The deterministic code space is finite.  Conditioning on all private and
shared random choices turns any randomized protocol into a probability
distribution $P$ on deterministic encoder-decoder pairs.  Every pair obeys the
converse, hence
\[
  \mathbb E_{(e,d)\sim P}[D(e,d)]
  \ge\frac{2(\N-M)}{n\N}.
\]
The deterministic star-splitting construction attains equality, so
randomization cannot improve the optimum.  The same argument applies to any
real probability mass on the finite code space.  The Lean declaration discussed
in Section~\ref{sec:verification} formalizes the rational-mass version.

The fiber converse in Section~\ref{sec:proof} is valid for every $M$, not only
for the range where equality is attained.  Thus any code with distortion at
most $D$ must satisfy
\[
  M\ge\N\left(1-\frac{nD}{2}\right).
\]
For the stated values of $D$, the right-hand side is at least $\N/n$, where the
star construction applies.  Taking the least integer therefore proves
Corollary~\ref{cor:inverse}.  The distortion interval is exactly the image of
$M\in[\N/n,\N]$.

\begin{remark}
The formula does not extend below the stated range.  With one message, the
best reconstruction is chosen coordinatewise.  At each coordinate, every
label occurs $(n-1)!$ times, so the minimum total error is
$n(n!-(n-1)!)=(n-1)n!$.  This equals $12$ at $n=3$ and $72$ at $n=4$, while
extending $2(n!-M)$ would predict $10$ and $46$, respectively.
\end{remark}

\section{A fixed-format example}\label{sec:packet}

We apply the theorem to one specified packet language, not to arbitrary bit
strings of the same length.  Let
$\mathcal Y$ be the set of distinct matrices returned by the format's decoder,
and allow an otherwise unrestricted abstract sender and receiver to use
$\mathcal Y$ as their message alphabet.

The 256-byte format has a fixed 74-byte header, eight positive finite binary32
scales (32 bytes), an $8\times8$ body of signed 4-bit codes (32 bytes), and 118
zero padding bytes.  The magic string, version, flags, shape, quantization
width, scale count, code count, and codec identifier are fixed.  Each code is
one of $-7,-6,\ldots,7$; the unused nibble value is rejected.  A SHA-256 digest
in the header is recomputed from the packet with its digest field zeroed, so it
is determined by the scale and code fields and contributes no independent
choice.  Acceptance additionally requires every scale to be positive and
finite.
The number of positive finite binary32 values is
\[
  F=255\cdot2^{23}-1=2{,}139{,}095{,}039.
\]
Consequently, the exact number of decoder-accepted packets for the fixed codec
and shape is
\begin{equation}\label{eq:upper-count}
  U=F^8 15^{64},
  \qquad \log_2 U\approx497.995826.
\end{equation}

There is also an explicit encoder-reachable family of pairwise distinct decoded
matrices.  In each of eight columns, either use the zero column or choose a
positive finite scale and a code vector with at least one saturated entry.
There are $15^8-13^8$ such vectors, giving
\begin{equation}\label{eq:lower-count}
  L=\bigl(F(15^8-13^8)+1\bigr)^8,
  \qquad \log_2 L\approx493.573744.
\end{equation}
For scale $s_j$ and code $z_{ij}$, the decoder returns the matrix entry
$y_{ij}=s_jz_{ij}$ in binary64.  A binary32 scale has at most 24 significant
bits, and multiplication by an integer of magnitude at most seven requires at
most 27, so this product is exact in binary64.  The maximum magnitude in every
nonzero constructed column is seven times the scale.  The decoded column
therefore determines both the scale and the code vector.  Thus
\begin{equation}\label{eq:Y-bounds}
  L\le|\mathcal Y|\le U.
\end{equation}

Exact integer comparison gives
\[
  95!\le L\le U<96!.
\]
The decoded message alphabet can therefore represent all $95!$ permutations
injectively, but it cannot represent all $96!$ permutations injectively.

\begin{corollary}[Ninety-six permutations]\label{cor:packet}
For the uniform 96-permutation task, let
$D_{96}^{\mathrm{format}}=D_{96}^*(|\mathcal Y|)$.  Then
\[
  \frac{2(96!-U)}{96\cdot96!}
  \le D_{96}^{\mathrm{format}}
  \le\frac{2(96!-L)}{96\cdot96!}.
\]
The two endpoints are approximately $0.369102\%$ and $2.003370\%$.
\end{corollary}

\begin{proof}
Both $L$ and $U$ lie in the high-rate interval $[96!/96,96!]$.  Combine
\eqref{eq:Y-bounds}, monotonicity in the message count, and
Theorem~\ref{thm:main} at $M=U$ and $M=L$.
\end{proof}

The corollary is abstract.  It does not show that a learned communication
system realizes or uses this alphabet, and it gives no converse for a different
256-byte protocol, whose message language could be much larger.  It supplies no
evidence about learned or heterogeneous-model key/value-cache transfer and no
efficiency comparison with text.

\section{Related work and scope}\label{sec:related}

Classical permutation source codes use permutations to quantize ordinary
real-valued sources \cite{BergerJelinekWolf1972}; that use of ``permutation
code'' is distinct from compressing a random permutation.  Wang, Mazumdar, and
Wornell developed a rate-distortion theory for uniformly random permutations
under Kendall tau, Spearman footrule, Chebyshev, and inversion-$\ell_1$
distortions \cite{WangMazumdarWornell2015}.  Farnoud Hassanzadeh, Schwartz, and
Bruck gave bounds under Kendall tau and Chebyshev distortions
\cite{FarnoudSchwartzBruck2016}.  Gao and Li used dislocation-count errors in an
external approximate-sorting problem \cite{GaoLi2023}.  These results use
different metrics or asymptotic regimes and do not give the finite
coordinate-Hamming curve in Theorem~\ref{thm:main}.

The Hamming permutation space is also a mature coding-theory object.  Blake,
Cohen, and Deza established a foundational permutation-code framework
\cite{BlakeCohenDeza1979}, while Frankl and Deza proved code-anticode
cardinality bounds \cite{FranklDeza1977}.  Quistorff surveys packing and
covering \cite{Quistorff2006}.  Cameron and Wanless, and later Hendrey and
Wanless, study worst-case covering radius
\cite{CameronWanless2005,HendreyWanless2020}; Cameron and Gadouleau study
worst-case remoteness \cite{CameronGadouleau2012}.  These quantities optimize
minimum distance, code cardinality, or worst-case distance with centers in
$S_n$.  Our objective partitions the uniform source, minimizes average
distance, and allows a center anywhere in $[n]^n$.  The center $(1,1)$ at
$n=2$ is the smallest witness that the two center classes differ.

One-way \textsc{Index} and random access coding ask a related delayed-query
question.  Kremer, Nisan, and Ron give one-way randomized communication bounds
for unconstrained strings \cite{KremerNisanRon1999}.  Chung, Liao, and Qian
derive an entropic random-access bound for correlated variables as part of
their work on function inversion with quantum advice
\cite{ChungLiaoQian2020}.  Neither result captures the two-repair cell geometry
or the star decomposition of $S_n$.

\section{Formal and executable verification}\label{sec:verification}

The deterministic theorem and Lemma~\ref{lem:cell} are formalized in Lean
4.32.2 with Mathlib 4.32.2.  The formal development also checks the normalized
formula and a rational finite-mixture converse.  The real-valued randomized
extension in Theorem~\ref{thm:main} follows from the same averaging argument in
Section~\ref{sec:random}.  Exact finite controls exhaust every subset of $S_3$
against every word in $[3]^3$, reproduce the complete $n=3$ curve, check the
star construction through $n=6$, and check every high-rate message count at
$n=4$.  The accompanying archive gives the declaration-level claim map,
cryptographic identities, replay commands, and below-range controls.

\paragraph{Data and code availability.}
The paper source, Lean development, exact evaluators, machine-readable records,
tests, and one-command verifier form the accompanying reproducibility archive.
No model weights, empirical dataset, private service, or specialized hardware
is required to check the theorem.

\paragraph{Research-system disclosure.}
Beyond, the research system operated by Nth Research Collective, materially
assisted with literature retrieval, hypothesis generation, exact computation,
formalization, proof critique, adversarial review, and drafting.  Ian
D'Ambrosio selected the target, directed the investigation, reconciled the
evidence, verified the final claims, and accepts full responsibility for the
manuscript.  Beyond is not an author.

\clearpage
\bibliographystyle{plain}
\bibliography{references}

\end{document}